\documentclass[11pt,a4paper,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[width=150mm,height=234mm,headheight=15pt,headsep=7mm,
            footskip=24pt,centering]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\usepackage{fancyhdr}
\allowdisplaybreaks[1]
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\rt}{\operatorname{rt}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\cyc}{\mathcal H}
\newcommand{\wt}{\mathcal W}
\newcommand{\zeros}{\mathcal Z}
\newcommand{\Gdual}{\widehat G}
\newcommand{\charact}[1]{\mathrm{e}(#1)}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\detokenize{#1}}}
\newcommand{\Cerny}{\v{C}ern\'y}
\makeatletter
\def\@settitle{\begin{center}\fontsize{17}{21}\selectfont\bfseries\@title\end{center}}
\makeatother
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\hypersetup{pdftitle={Subquadratic Reset Bounds for Synchronizing Automata with Group Actions},
 pdfauthor={Kefeng Liu and Aifa Wang},
 pdfkeywords={synchronizing automata, reset threshold, group actions, cyclic quotients},
 pdfsubject={Finite groups, cyclic quotients and short extending words}}
\title[Subquadratic reset bounds for group actions]{Subquadratic Reset Bounds for\\
Synchronizing Automata with Group Actions}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center,\newline
  \hspace*{\parindent}Chongqing University of Technology, Chongqing 400054, China}
\email{\href{mailto:kefengliu@cqut.edu.cn}{kefengliu@cqut.edu.cn}}
\author{Aifa Wang}
\address[Aifa Wang]{School of Mathematical Sciences,\newline
  \hspace*{\parindent}Chongqing University of Technology, Chongqing 400054, China}
\email{\href{mailto:wangaf@cqut.edu.cn}{wangaf@cqut.edu.cn}}
\date{}
\begin{document}
\begin{abstract}
Let a synchronizing automaton on a group of order $n$ contain
the right translations by an arbitrary generating set. We bound
the length of an extending word by assigning a weight to each
irreducible constituent of a permutation submodule. The weight
is the smaller of the dimension and one plus the directed
diameter of the image group.
For nonabelian finite simple groups we obtain a reset bound of
$O(n^{54/35}(\log n)^C)$ with an absolute constant $C$. For
$\PSL_2(q)$ the bound is $n^{4/3+o(1)}$. The proof counts
conjugacy classes of cyclic subgroups using maximal tori.
For $(\Z/N\Z)^d$ with $d\ge2$ fixed, the bound is
$O_d((N/\varphi(N))n^{2-1/d+1/d^2})$, and for $\F_p^3$ it is
$O(n^{13/9})$. These estimates are uniform in the generators
and the additional letters. In the abelian case we fix the
generators and vary the cyclic quotient. For the coordinate
generators of $\F_p^d$ the proportion of nontrivial cyclic
quotients of directed diameter greater than $L$ is of order
$p/L^d$ throughout $p^{1/d}\le L\le p/4$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $A$ generate a finite group $G$ of order $n$. Consider a
synchronizing automaton on $G$ whose alphabet contains the right
translations $x\mapsto xa$ for $a\in A$. The other letters are
arbitrary maps from $G$ to itself. How small an upper bound on the
length of a shortest reset word follows from the structure of $G$
alone?

For cyclic groups one may need $(n-1)^2$ letters \cite{Cerny}.
Thompson's regular cluster theorem
\cite[Theorems~1.1 and~1.2]{Thompson} gives the matching upper
bound for every finite group in its regular action. We seek a
power saving uniform in $A$. The distinction already appears at
order $p^3$ for $p$ prime. The cyclic group admits the quadratic
examples, whereas on $\F_p^3$ we will show that $O(p^{13/3})$
letters suffice.

A complete deterministic automaton $\A=(Q,\Sigma)$ consists of a
finite set of states and a finite alphabet of maps $Q\to Q$. Words
act on the right, so $x(uv)=(xu)v$. A \emph{reset word} is a word
$w$ for which $|Qw|=1$. An automaton admitting a reset word is
\emph{synchronizing}. Its \emph{reset threshold} $\rt(\A)$ is the
least length of a reset word. The \Cerny\ conjecture asserts that
$\rt(\A)\le(n-1)^2$ for every synchronizing automaton on $n$
states. Throughout, $n=|Q|\ge2$ and $\A$ is synchronizing.
Lengths count the given letters. In particular, an inverse can
require many letters.

\subsection{An extension bound for transitive actions}
For $\varnothing\ne S\subsetneq Q$, put
\[
   w^{-1}S=\{x\in Q:xw\in S\},\qquad
   e(S)=\min\{|w|:|w^{-1}S|>|S|\},
\]
where an empty minimum is infinite. We say that such a word
\emph{extends} $S$. To pass to a reset word, start with a fibre of size at least
two of a singular letter. Such a letter exists since $n>1$ and
the automaton is synchronizing. If the current set is $u^{-1}\{x\}$,
an extension $w$ replaces it by $(wu)^{-1}\{x\}$. Each cardinality
occurs at most once. Consequently
\begin{equation}\label{eq:sum}
            \rt(\A)\le 1+\sum_{j=2}^{n-1}\max_{|S|=j}e(S).
\end{equation}

Suppose that $A\subseteq\Sigma$ consists of permutations generating
a transitive group $G$ on $Q$. Then $e(S)$ is finite for every
nonempty proper $S$. Indeed, a reset word can be followed by a
word in $A^*$ taking its image into $S$. Let $\Delta$ be the
directed Cayley diameter of $G$ in $A$. For a fixed target $S$ put
\[
 \Delta(S)=\max_{g\in G}\min\{|u|:u\in A^*,\ u^{-1}S=g^{-1}S\}.
\]
This is the greatest distance from $S$ in its orbit under inverse
images. It is at most $\Delta$. For a regular abelian action it is
the directed diameter of $G/\operatorname{Stab}_G(S)$ in the
images of $A$.

For an irreducible $G$-module $U$ over $\Q$ or $\C$, let $\Delta_U$
be the directed diameter of $G/\ker U$ in the images of $A$. Put
\begin{equation}\label{eq:cost}
 b(U)=\min\{\dim U,1+\Delta_U\},\qquad
 \wt(M)=\sum_U [M:U]\,b(U),
\end{equation}
where $[M:U]$ is the multiplicity of $U$ in $M$ and the sum is over
isomorphism classes. Let $K_S$ be the space of zero-sum rows on $Q$
orthogonal to the indicators of all translates of $S$.

\begin{mainthm}\label{thm:weight}
Suppose that the letters in $A\subseteq\Sigma$ act as permutations
generating a transitive group $G$ on $Q$. For every nonempty
proper $S\subset Q$,
\begin{equation}\label{eq:weight}
      e(S)\le 1+\Delta(S)+\wt(K_S)\le 1+\Delta+\wt(K_S).
\end{equation}
The bound holds over either field, with all dimensions and
multiplicities taken over that field.
\end{mainthm}

The terms have different origins. We first find a word whose
preimage sizes on the translates of $S$ are not all equal.
Each constituent of $K_S$ contributes at most its weight to this
search. A final translation selects a positive deviation from the
mean. Only this last step uses $\Delta(S)$.

\subsection{The regular action}
In the next two theorems $Q=G$ and the translations by $A$ are
among the letters. All estimates are uniform in $A$ and the
additional letters. Subscripts on $\ll$ and $\asymp$ indicate
dependence of the implied constants.

\begin{mainthm}\label{thm:simple}
For every nonabelian finite simple group $G$ of order $n$,
\[
                 \rt(\A)\ll n^{54/35}(\log n)^C
\]
with an absolute constant $C$. For $G=\PSL_2(q)$ we have
$\rt(\A)\le n^{4/3+o(1)}$. For alternating groups and simple
groups of Lie type whose rank tends to infinity we have
$\rt(\A)\le n^{3/2+o(1)}$.
\end{mainthm}

The complex regular module gives a bound in terms of the sum of
the character degrees. For the rational regular module we bound
the composition length by the largest complex degree times the
number of conjugacy classes of cyclic subgroups. At fixed Lie rank $r\ge2$, counting these
subgroups in maximal tori saves a factor of the field parameter
up to logarithms. The largest exponent, $54/35$, occurs for
$\PSL_6(q)$ and $\mathrm{PSU}_6(q)$ in this estimate.
Section~\ref{sec:products} treats direct products, including
repeated factors. For example, if $H$ is a fixed nonabelian group
and $a(H)$ is the sum of its complex character degrees, the
exponent for $H^r$ is at most $1+\log_{|H|}a(H)+o(1)$ as
$r\to\infty$. Here $a(H)<|H|$.

For an abelian group the irreducible rational constituents
correspond to cyclic quotients. Write $\varphi$ for Euler's
totient function.

\begin{mainthm}\label{thm:abelian}
Let $G=C_N^d$, where $C_N=\Z/N\Z$, $N\ge2$ and $d\ge2$ is fixed.
Then, with $n=N^d$,
\begin{equation}\label{eq:mainab}
    \rt(\A)\ll_d \frac{N}{\varphi(N)}\,n^{2-1/d+1/d^2}.
\end{equation}
If $N$ is a power of a prime $p$, then
\begin{equation}\label{eq:mainp}
    \rt(\A)\ll_d n^{1+1/d}+p^{-1}n^{2-1/d+1/d^2}.
\end{equation}
\end{mainthm}

For $\F_p^2$, $\F_p^3$ and $\F_p^4$ the exponents are $3/2$,
$13/9$ and $25/16$, respectively. Su's two extension estimates
\cite[Lemmas~3 and~4]{Su} already give $O(p^3)$ in dimension two
and $O(p^5)$ in dimension three. In the latter case the cost at
cardinalities divisible by $p$ drops from order $p^3$ to
$O(p^{7/3})$. Proposition~\ref{prop:limit} gives matching orders
for the sum of the separate bounds over cardinalities. Whether a
single automaton can force costs of this order remains open.

\subsection{Related work}
Rystsov \cite{Rystsov} used extensions to bound reset lengths
for regular automata. Dubuc \cite{Dubuc} proved the \Cerny\ bound in the
presence of a full cycle. Steinberg \cite{Steinberg,Averaging}
used rational representations and averaging to relate extensions
to the diameter of a group. For example, Steinberg's
Theorem~3.4 in \cite{Steinberg} gives the bound
$1+(n-2)(n-m(G)+\Delta)$ in the regular action, where $m(G)$
is the largest dimension of an irreducible rational $G$-module.
In his Lemma~5.1, lengths of coset representatives for the
kernel of a representation enter the extension argument.
Theorem~\ref{thm:weight} sums the costs of the simple
factors of $K_S$.

For cyclic $G$, Ganz \cite[Theorem~1.1 and Section~3]{Ganz} uses a
filtration by the number of additional letters. He proves that the
largest reset threshold over all synchronizing completions is
$o(n^2)$ along a sequence precisely when $\Delta=o(n)$. The upper
bound $1+(n-2)(\tau(n)-1)(1+\Delta)$ in his formula~(1) also follows
from Theorem~\ref{thm:weight}, since $\Q G$ has one rational
constituent for each divisor of $n$, and $K_S$ omits the trivial
constituent and at least one other. Here $\tau$ is the divisor
function.

Su \cite{Su} proves the square bound for $p$-groups. For a
transitive permutation subalphabet, Su \cite{SuTrans} also gives
a subcubic bound for reaching minimum rank without a diameter
hypothesis. Our power savings use the particular groups in
Theorems~\ref{thm:simple} and~\ref{thm:abelian}. The proofs of the
three main theorems do not use the reset bounds of Su or Thompson.
Section~\ref{sec:relative} treats a transitive action on a subset
into which a single word sends all states.

Amir and Gurel-Gurevich \cite[proof of Theorem~1]{Amir} obtained
the prime-order upper tail appearing in
Proposition~\ref{prop:tail}. Marklof and Str\"ombergsson \cite{MS}
and Shapira and Zuck \cite{SZ} studied limiting distributions
for random Cayley graphs. The limiting law for directed circulant
graphs has a precise tail asymptotic \cite[Remark~1.3]{MS}.
Our two-sided estimate holds at each prime, uniformly over
the range of lengths in \eqref{eq:sharp}. El-Baz, Huang and Lee
\cite[Corollary~1.1]{EHL} give an effective limit law for symmetric
steps sampled from primitive tuples at each modulus in dimension
at least three. In
Theorem~\ref{thm:mean} we fix the generators and vary the cyclic
quotient. The modulus may be composite, and the prescribed
generating set need not contain a basis.

\section{Extending a subset}\label{sec:extension}

\subsection{Spanning by short words}
Let a finite alphabet $A$ act linearly on a finite-dimensional row
space $M$ over a field $K$. We write $yP_u$ for the image of $y$
under a word $u$ and take $P_\varepsilon=I$ for the empty word.
A submodule is a subspace invariant under every letter of $A$.

\begin{samepage}
\begin{lemma}\label{lem:span}
Fix a composition series of a nonzero module $M$. For each simple
factor $U$ of the series, choose a positive integer $b_U$ such
that, for every $0\ne y\in U$, the vectors $yP_u$ with
$u\in A^*$ and $|u|<b_U$ span $U$. Let $B$ be the sum of these
integers, counting each occurrence. If $Y$ generates $M$ as a
module, then
\[
       M=\Span_K\{yP_u:y\in Y,\ u\in A^*,\ |u|<B\}.
\]
\end{lemma}
\end{samepage}

\begin{proof}
Let $L$ be the penultimate term of the series, and put $U=M/L$.
Some $y\in Y$ has nonzero image in $U$. Among its images under words
of length less than $b_U$, choose vectors $v_1,\ldots,v_k$ which
project to a basis of $U$. Their span $E$ complements $L$ as a vector
space. Let $\pi$ be the projection onto $E$ along $L$.

The vectors
\[
     y-\pi(y)\quad(y\in Y),\qquad
     v_iP_a-\pi(v_iP_a)\quad(1\le i\le k,\ a\in A)
\]
belong to $L$ and generate it as a module. Indeed, if $L'$ is the module they
generate, then $E+L'$ contains $Y$ and is invariant under every
letter. Hence $E+L'=M$ and $L'=L$.

Each displayed vector is a linear combination of images of elements
of $Y$ under words of length at most $b_U$. If $L\ne0$, induction
on the length of the series spans $L$ using at most $B-b_U-1$
further letters. Together with the $v_i$ this proves the assertion.
When $L=0$ the $v_i$ already span $M$.
\end{proof}

For any simple factor one may take $b_U=\dim U$. Indeed, the spans
of the images of $y$ under words of length at most $j$ start in
dimension one. Equality at two consecutive indices makes the
smaller space invariant, hence equal to $U$. For a group module one
may also take $b_U=1+\Delta_U$, since words of length at most
$\Delta_U$ realize the entire group action on $U$. This proves
the spanning property for the minimum in \eqref{eq:cost}. The
function $\wt$ is additive on short exact sequences by the
Jordan--H\"older theorem.

\subsection{Rows arising from actual words}
For a state $q$, let $\delta_q$ be the corresponding unit row.
The transition matrix of a word $w$ is specified by
$\delta_qP_w=\delta_{qw}$. Let $c$ be the all-ones row and write
$\one_S$ for the indicator column of $S$. Denote by $V$ the space
of rows with coordinate sum zero. Set
\[
        z_w=cP_w-c,\qquad
        K_S=\{y\in V:yP_g\one_S=0\text{ for all }g\in G\}.
\]
Then $z_w\in V$ and $K_S$ is a $G$-submodule. For words $u,v,w$ we have
\begin{equation}\label{eq:imb}
      z_{uv}=z_uP_v+z_v,\qquad
      z_{wu}=z_wP_u\quad (u\in A^*).
\end{equation}
The second follows from $cP_u=c$ for a permutation word $u$.

\begin{proof}[Proof of Theorem~\ref{thm:weight}]
We first find a word $w$ of length at most $1+\wt(K_S)$ such that
$z_w\notin K_S$. Start with $L=0$. At each stage $L$ will be a
$G$-submodule of $K_S$ spanned as a vector space by rows $z_v$
with $|v|\le\wt(L)$.

There is a word $w$ of length at most $\wt(L)+1$ with $z_w\notin L$.
Otherwise $z_a\in L$ for every $a\in\Sigma$, and for each of the
chosen spanning rows we have
\[
                     z_vP_a=z_{va}-z_a\in L .
\]
Thus $L$ is invariant under the entire alphabet. The first identity
in \eqref{eq:imb} then puts every $z_w$ in $L$. For a reset word $w$,
however, $z_w\one_S$ equals either $n-|S|$ or $-|S|$. Both are
nonzero, a contradiction.

If $z_w\in K_S$, enlarge $L$ to
\[
                L'=L+\Span\{z_wP_g:g\in G\}.
\]
The image of $z_w$ generates $L'/L$. By Lemma~\ref{lem:span} its
images under words $u\in A^*$ of length at most $\wt(L'/L)-1$
span this quotient. Each such image lifts to an actual row
$z_{wu}$ by \eqref{eq:imb}, and
\[
           |wu|\le \wt(L)+1+\wt(L'/L)-1=\wt(L').
\]
The required spanning property therefore holds for $L'$. The
dimension increases strictly, so eventually $z_w\notin K_S$.

For this last $w$ at least one number $z_wP_g\one_S$ is nonzero.
Their mean over $G$ is zero, since the mean of the columns
$P_g\one_S$ is the constant column with entry $|S|/n$. Choose
a positive term. We need only a word $u\in A^*$ such that
$u^{-1}S=g^{-1}S$, so $|u|\le\Delta(S)$ suffices. Then
\[
              |(wu)^{-1}S|-|S|=z_wP_g\one_S>0 .
\]
The length of $wu$ is at most $1+\wt(K_S)+\Delta(S)$.
\end{proof}

All the linear combinations above serve to retain a nonzero
pairing. The choice of sign is made only in the last average,
where every term comes from a word.

\subsection{Multiplicity bounds}
Write the complex permutation module as
\[
       \C^Q\simeq\mathbf{1}\oplus
              \bigoplus_{\rho\ne\mathbf{1}} m_\rho U_\rho ,
\]
where $\mathbf{1}$ is the trivial module and $\rho$ runs through
the irreducible complex representations of $G$.

\begin{corollary}\label{cor:mult}
For every nonempty proper $S\subset Q$,
\begin{equation}\label{eq:mult}
          e(S)\le (1+\Delta)\sum_{\rho\ne\mathbf{1}}m_\rho
                \le (1+\Delta)(R-1),
\end{equation}
where $R$ is the number of $G$-orbits on $Q\times Q$.
For the regular action, write $k(G)$ for the number of conjugacy
classes and $a(G)=\sum_{\rho\in\Irr(G)}\dim U_\rho$. Then
\begin{equation}\label{eq:regular}
  e(S)\le (1+\Delta)(a(G)-1)
       \le (1+\Delta)\sqrt{(n-1)(k(G)-1)} .
\end{equation}
\end{corollary}

\begin{proof}
If $x\in S$ and $y\notin S$, then
$(\delta_x-\delta_y)\one_S=1$, so $K_S$ is proper in $V$.
Its composition length is at most $\sum_{\rho\ne\mathbf{1}}m_\rho-1$.
Use $b(U)\le1+\Delta$ in \eqref{eq:weight}. A matrix commuting
with the action is constant on each orbit in $Q\times Q$, and
conversely. Schur's lemma therefore gives
$R=1+\sum_{\rho\ne\mathbf{1}}m_\rho^2$.

In the regular representation $m_\rho=\dim U_\rho$. There are
$k(G)-1$ nontrivial irreducible characters and the sum of the
squares of their degrees is $n-1$. Apply Cauchy--Schwarz.
\end{proof}

In particular, a doubly transitive action gives $e(S)\le1+\Delta$.
Here $\Delta$ is a diameter of the group. Replacing it by the
diameter of the action on single states would require a different
averaging argument.

\begin{corollary}\label{cor:rational}
Let $c(G)$ count the conjugacy classes of cyclic subgroups,
including the trivial subgroup. Write $d_{\max}(G)$ for the
largest complex irreducible degree and $\ell_{\Q}(G)$ for the
composition length of the rational regular module. In the
regular action,
\begin{equation}\label{eq:rational}
\begin{aligned}
 e(S)&\le (1+\Delta)(\ell_{\Q}(G)-1),\\
 \ell_{\Q}(G)-1&\le
 \min\bigl\{\sqrt{(n-1)(c(G)-1)},\,d_{\max}(G)(c(G)-1)\bigr\}.
\end{aligned}
\end{equation}
\end{corollary}

\begin{proof}
The first inequality follows over $\Q$ just as in
\eqref{eq:mult}. Write $\Q G=\bigoplus_{i=0}^{h}m_iU_i$ for
pairwise nonisomorphic simple modules, with $U_0$ trivial and
$m_0=1$. A module endomorphism of $\Q G$ is determined by the
arbitrary image of the identity. Hence
\[
       n=\sum_{i=0}^h m_i^2\dim_{\Q}\operatorname{End}_G(U_i)
         \ge 1+\sum_{i=1}^h m_i^2.
\]
The characters of the $U_i$ are linearly independent. Indeed,
evaluate their linear extensions on the primitive central
idempotents of $\Q G$. Each character is constant on generators
of conjugate cyclic subgroups, since raising a generator to a
power prime to its order acts on its eigenvalues by a cyclotomic
automorphism and fixes its rational trace. Thus $h\le c(G)-1$.
Cauchy--Schwarz applied to $\ell_{\Q}(G)-1=\sum_{i=1}^h m_i$
gives the square-root bound. For each $i>0$ choose an irreducible
constituent $\rho$ of $\C\otimes_{\Q}U_i$. Comparing multiplicities
in the complex regular module gives
\[
 m_i\le m_i[\C\otimes_{\Q} U_i:\rho]\le[\C G:\rho]
       =\dim\rho\le d_{\max}(G).
\]
Summing gives the other bound.
\end{proof}

\section{Nonabelian finite simple groups}\label{sec:simple}

\subsection{Diameters and class numbers}
Write $D(G)$ for the maximum, over all generating sets $B$ of $G$,
of the diameter in $B\cup B^{-1}$. We shall use symmetric diameter
estimates to bound the length of words in $A$ alone. Babai
\cite[Theorem~1.4]{Babai} proved a comparison for individual
Cayley graphs. See also Skresanov \cite{Skresanov} for the
vertex-transitive case. With a maximum over generating sets the
following elementary argument suffices.

\begin{lemma}\label{lem:directed}
For every group $G$ of order $n\ge2$ and every generating set $A$,
\[
               \Delta\ll D(G)^2(\log n)^2 .
\]
\end{lemma}

\begin{proof}
Choose $B\subseteq A$ generating $G$ with $s=|B|\le\log_2 n$.
At each step adjoining an element outside the subgroup already
generated at least doubles its order. Put $D=D(G)$.

On functions on $G$ let $T_g f(x)=f(xg)$ and use the norm for
counting measure. If $f$ has mean zero, then
\begin{equation}\label{eq:energy}
  2\|f\|_2^2=\frac1n\sum_{g\in G}\|T_g f-f\|_2^2
    \le D^2\sum_{b\in B}\|T_b f-f\|_2^2 .
\end{equation}
Indeed, write $g$ as a product of at most $D$ elements of
$B\cup B^{-1}$. Telescoping and unitarity bound the norm of the
difference by $D\max_{b\in B}\|T_b f-f\|_2$, since
$\|T_{b^{-1}}f-f\|_2=\|T_bf-f\|_2$.

Now set $P=(2s)^{-1}\sum_{b\in B}(I+T_b)$. Convexity of the
squared norm and \eqref{eq:energy} give
\[
 \|Pf\|_2^2\le \frac1s\sum_{b\in B}
       \left\|\frac{f+T_bf}{2}\right\|_2^2
   =\|f\|_2^2-\frac1{4s}\sum_{b\in B}\|T_bf-f\|_2^2
   \le \left(1-\frac1{2sD^2}\right)\|f\|_2^2 .
\]
Apply this to $f=\one_{\{y\}}-1/n$. For
$j=\lceil4sD^2\log(2n)\rceil$ we have $\|P^j f\|_\infty<1/n$.
Thus $(P^j\one_{\{y\}})(1)>0$. Expanding the product and omitting
the identity steps gives a word of length at most $j$ in $B$
representing $y$.
\end{proof}

\begin{lemma}\label{lem:simple}
For nonabelian finite simple groups $G$ of order $n$,
\[
               D(G)=n^{o(1)},\qquad k(G)\ll n^{1/3}.
\]
If $G$ is not isomorphic to any $\PSL_2(q)$, then $k(G)\ll n^{1/4}$.
For alternating groups and groups of Lie type of growing rank,
$k(G)=n^{o(1)}$.
\end{lemma}

\begin{proof}
We use the classification of finite simple groups. If $G=A_l$,
Helfgott and Seress \cite[Main Theorem]{HS} give
\[
            D(G)\le\exp\bigl(O((\log l)^4\log\log l)\bigr).
\]
Each conjugacy class of the symmetric group splits into at most two
classes in $A_l$ upon intersection with $A_l$. Hence
$k(A_l)\le2p(l)\le 2^l$, where $p(l)$ is the number of partitions
of $l$ and the last bound counts ordered compositions. Both
estimates are $(l!/2)^{o(1)}$.

For groups of Lie type of bounded rank the product theorem of
Pyber and Szab\'o \cite[Theorem~2]{PS} gives $D(G)\le(\log n)^{O(1)}$, with
the exponent depending only on the rank bound. For rank $r$ tending
to infinity, the bound of Halasi, Mar\'oti, Pyber and Qiao
\cite[Theorem~1.1]{HMPQ} gives
\[
        D(G)\le q^{O(r(\log r)^2)},\qquad
        \log n\asymp r^2\log q .
\]
Here $q$ is the field parameter. These estimates imply
$D(G)=n^{o(1)}$ uniformly. For a given $\varepsilon>0$, first
choose a rank above which the second estimate is at most
$n^\varepsilon$, then apply the bounded-rank estimate below that rank.

Fulman and Guralnick \cite[Corollary~1.2 and Table~1]{FG}
give $k(G)\ll q^r$. We use the parameter of \cite[Table~1.3]{GM},
so for the Suzuki and Ree groups $q$ is the square root of the
usual field size \cite[Example~1.4.21]{GM}. With this convention
the leading power in the order formula is $q^D$, where $D$ is
the dimension of the underlying simple algebraic group. In the
classical types the dimensions are
\[
 \begin{array}{c|ccc}
  \text{type}&A_r,{}^2A_r&B_r,C_r&D_r,{}^2D_r\\ \hline
  D&r^2+2r&2r^2+r&2r^2-r .
 \end{array}
\]
The factors $1\pm q^{-j}$ have product bounded away from zero.
The central divisor is at most $r+1$ in type $A$ and its twist,
and at most four otherwise \cite[Example~1.5.6]{GM}. For the exceptional groups the
same order formulae give $D\ge r(r+2)$, as they do for the
classical groups. Thus $n\gg q^{4r}$ for $r\ge2$, since in type
$A$ the excess $r(r-2)$ in the exponent absorbs the central
divisor for $r\ge3$. In type $A_1$ we have $n\asymp q^3$.
Also $\log k(G)/\log n=O(1/r)$ for growing rank. The remaining
simple groups form a finite list \cite{Wilson}.
For the limiting exponent away from type $A_1$ see also
\cite[Corollary~2.3.3 in the arXiv version]{Bors}.
\end{proof}

\subsection{Cyclic subgroups in maximal tori}

Let $\nu(M)$ denote the number of cyclic subgroups of $M$,
including the trivial subgroup.

\begin{lemma}\label{lem:abelian-count}
If $M$ is finite abelian and generated by at most $r$ elements,
$r\ge2$, then
\[
              \nu(M)\ll |M|^{1-1/r}\log^2(2|M|).
\]
\end{lemma}

\begin{proof}
Write $M=C_a\times C_b\times U$ in invariant factors, largest
first, padding with trivial factors if necessary. Thus $b\mid a$
and $|U|\le b^{r-2}$. For $m\mid a$ the number of elements killed
by $m$ is at most $m\gcd(m,b)|U|$. Since
\[
 \frac{m}{\varphi(m)}
 \le \zeta(2)\prod_{p\mid m}(1+p^{-1})
 \le \zeta(2)\sum_{d\mid m}d^{-1}\ll\log(2m),
\]
counting generators gives
\[
 \nu(M)\ll |U|\log(2a)\sum_{m\mid a}\gcd(m,b)
       \le |U|\log(2a)\,\sigma(b)\tau(a/b),
\]
where $\sigma$ is the sum of divisors. Indeed $m/\gcd(m,b)$
divides $a/b$. Now $\sigma(b)\le b(1+\log b)$ and
$\tau(a/b)\le2\sqrt{a/b}$, so $\nu(M)\ll
|U|\sqrt{ab}\log^2(2a)$. Since $|M|=ab|U|\le ab^{r-1}\le
(ab)^{r/2}$, we have $|U|\sqrt{ab}\le|M|^{1-1/r}$.
\end{proof}

We now estimate $c(G)$ at fixed rank, with $q$ as in
Lemma~\ref{lem:simple}. References to \cite{FG,GM,LMT}
use the numbering of the cited arXiv versions.

\begin{lemma}\label{lem:tori}
Let $G$ be a finite simple group of Lie type of absolute rank $r$,
and let $D$ be the dimension of the corresponding algebraic group.
Then $n\asymp_r q^D$, $d_{\max}(G)\ll_r q^{(D-r)/2}$, and
\[
 c(G)\ll_r q^{r-1}\log^2(2q)\quad(r\ge2),\qquad
 c(G)=q^{o(1)}\quad(r=1).
\]
\end{lemma}

\begin{proof}
We may omit finitely many small parameters. Write
$H=\mathbf G^F$, with $\mathbf G$ simple and simply connected
over an algebraic closure of $\F_p$ and $F$ a Steinberg map,
so that $G=H/Z(H)$. A surjection sends conjugacy classes of
cyclic subgroups onto those of the quotient, by lifting a
generator. Thus $c(G)\le c(H)$. Inflation gives
$d_{\max}(G)\le d_{\max}(H)$. The order formula
\cite[Table~1.3 and Remark~1.6.6(a)]{GM} gives
$|H|\asymp_r q^D$ and $|H|_p=q^{(D-r)/2}$, where $|H|_p$
is the $p$-part of $|H|$. The centre has bounded order for fixed $r$.

Choose an $F$-stable maximal torus $T$ in an $F$-stable Borel
subgroup and put $W=N_{\mathbf G}(T)/T$. For $w\in W$ put
\[
             T[w]=\{t\in T:wF(t)=t\}.
\]
Each $T[w]$ is conjugate in $\mathbf G$ to a subgroup $M_w$ of
$H$, and all finite maximal torus types occur in this way
\cite[Example~1.4.10 and \S1.6.19]{GM}. Indeed, for a
lift $\dot w$ to the normalizer take $g$ with $g^{-1}F(g)=\dot w$.
Then $M_w=gT[w]g^{-1}$. The torus order formula
\cite[Remark~1.6.11 and \S1.6.19]{GM} gives
\[
          (q-1)^r\le |T[w]|\le(q+1)^r,
\]
since the order is the value at $q$ of the characteristic
polynomial of a finite-order operator in dimension $r$.

For the classical groups, Seitz's bound
\cite[Theorem~4.3]{LMT} gives
\[
 d_{\max}(H)\le \frac{|H|/|H|_p}{\min_{w\in W}|M_w|}
                       \ll_r q^{(D-r)/2}.
\]
For the exceptional groups, including the Suzuki and Ree groups,
Larsen, Malle and Tiep \cite[Theorem~1.2 and proof of
Proposition~4.2]{LMT} give $d_{\max}(G)\ll |H|_p$.

Let $N$ be the number of $F$-stable $W$-orbits on $T$.
Counting pairs $(w,t)$ with $wF(t)=t$ gives
\[
      N=\frac{1}{|W|}\sum_{w\in W}|T[w]|\ge(q-1)^r .
\]
Indeed $F$ induces an automorphism of $W$. Each stable orbit
contributes $|W|$ pairs by orbit--stabilizer, and other orbits
contribute none. Two elements of $T$ conjugate in $\mathbf G$
are $W$-conjugate. To see this, if $xtx^{-1}=s\in T$, then
$xTx^{-1}$ and $T$ are maximal tori of
$C_{\mathbf G}(s)^\circ$. Conjugating one to the other in that
group makes $x$ normalize $T$ \cite[\S1.1.9 and Theorem~1.3.3]{GM}.

Each stable orbit contains some $t\in T[w]$, which is conjugate
in $\mathbf G$ to an element of $M_w$. Distinct orbits give
distinct $\mathbf G$-classes, so the union of the $M_w$ meets
at least $N$ distinct $H$-classes. A cyclic subgroup with a generator conjugate into
this union is conjugate to a subgroup of some $M_w$. Each
remaining element class accounts for at most one further class
of cyclic subgroups. We obtain
\begin{equation}\label{eq:toruscount}
           c(H)\le k(H)-N+\sum_{w\in W}\nu(M_w).
\end{equation}
Fulman and Guralnick \cite[Theorem~1.1(2) and Table~1]{FG}
give $k(H)\le q^r+O_r(q^{r-1})$. In their table the parameter
for the Suzuki and Ree groups is our $q^2$. Thus
$k(H)-N=O_r(q^{r-1})$. Each $M_w$ is isomorphic to a finite
subgroup of a product of $r$ multiplicative groups and hence
is generated by at most $r$ elements. Since $|W|$ is bounded
in terms of $r$, Lemma~\ref{lem:abelian-count} proves the claim
for $r\ge2$. For $r=1$ the tori are cyclic, so
$\nu(M_w)=\tau(|M_w|)=q^{o(1)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:simple}]
At fixed Lie rank $r$ we have $\Delta\ll_r(\log n)^{O_r(1)}$ by
Lemma~\ref{lem:directed} and \cite[Theorem~2]{PS}.
For $r=1$, \eqref{eq:rational} and Lemma~\ref{lem:tori}
give $e(S)\le n^{1/3+o(1)}$. For $r\ge2$ they give
\[
 e(S)\ll_r q^{(D+r-2)/2}(\log n)^{O_r(1)}
       \ll_r n^{1/2+(r-2)/(2D)}(\log n)^{O_r(1)}.
\]
Since $D\ge r(r+2)$, we have
\[
 \frac{r-2}{2D}\le\frac{r-2}{2r(r+2)}\le\frac{3}{70}.
\]
The last inequality is equivalent to $(r-5)(3r-14)\ge0$,
which holds for every integer $r\ge2$, with equality at $r=5$.

For alternating groups and groups of growing rank,
\eqref{eq:regular} and Lemmas~\ref{lem:directed}
and~\ref{lem:simple} give $e(S)\le n^{1/2+o(1)}$.
For uniformity, choose an absolute rank cutoff above which
$\Delta\ll n^{1/50}$ and $k(G)\ll n^{1/25}$, by Lemma~\ref{lem:directed} and
the estimates in the proof of Lemma~\ref{lem:simple}. Then \eqref{eq:regular}
gives $e(S)\ll n^{1/2+1/25}$. For the finitely many ranks
$r\ge2$ below this cutoff take the largest logarithmic exponent.
The bounds for alternating groups and type $A_1$ have a strict
power saving over $n^{1/2+3/70}$. Finitely many exceptions
affect only the constant. Summing in \eqref{eq:sum} gives
$1+1/2+3/70=54/35$ and the two remaining assertions.
\end{proof}

\begin{remark}\label{rem:sharp-product}
For $G=\PSL_6(q)$ the product in the last bound of
\eqref{eq:rational}, multiplied by $n$, satisfies
\[
             n\,d_{\max}(G)(c(G)-1)\gg n^{54/35}.
\]
Indeed, let $E$ be the image of the diagonal torus. Then
$|E|=(q-1)^5/\gcd(6,q-1)$. For a fixed $x\in E$, at most
$6!(q-1)$ elements $y\in E$ generate a conjugate of
$\langle x\rangle$. In fact $y$ is conjugate to one of at most
$q-1$ powers of $x$. A diagonal lift of $y$ agrees with a lift of
that power up to a permutation of the entries and a central scalar.
Hence $c(G)\ge |E|/(6!(q-1))\gg q^4$. Also
$d_{\max}(G)\ge\sqrt{n/k(G)}\gg q^{15}$ since $n\asymp q^{35}$
and $k(G)\ll q^5$. Thus the exponent is sharp up to logarithms
for this product. The example gives no lower bound for either
$\ell_{\Q}(G)$ or the reset threshold.
\end{remark}

\begin{example}
For $G=\PSL_2(q)$ with $q\ge4$, the regular action has degree
$\asymp q^3$ and gives $\rt(\A)\le q^{4+o(1)}$. The action on
the projective line has degree $q+1$ and is doubly transitive.
In this action \eqref{eq:mult} gives $\rt(\A)\ll q(\log q)^{O(1)}$.
\end{example}

\section{Direct products}\label{sec:products}

Throughout this section $Q=G$ and $\Sigma$ contains the right
translations by a generating set $A$ of $G$.
The character-degree sum satisfies
\begin{equation}\label{eq:prod}
                       a(H\times J)=a(H)a(J).
\end{equation}
Indeed, the irreducible representations of the product are precisely
the external tensor products of irreducible representations of its
factors. To use \eqref{eq:prod} we need a diameter bound even when
the given translations change many coordinates at once.

\begin{proposition}\label{prop:prod}
Let $G=\prod_{i=1}^r S_i$ be any product of nonabelian finite
simple groups, where repetitions are allowed. For the regular action,
\begin{equation}\label{eq:semisimple}
   \rt(\A)\le n^{1+o(1)}\prod_{i=1}^r a(S_i)
             \le n^{341/200+o(1)} .
\end{equation}
If $\min_i |S_i|\to\infty$, the exponent is at most $5/3+o(1)$.
Under this last hypothesis it is at most $13/8+o(1)$ if no factor
is isomorphic to a group $\PSL_2(q)$, and at most $3/2+o(1)$
if all the factors are alternating.
\end{proposition}

\begin{proof}
Write $D_*=\max_i D(S_i)$. For $r\ge2$, Dona's product diameter
theorem \cite[Theorem~1.1(b)]{Dona} gives
\[
                 D(G)\ll r^3(1+\log n)(1+D_*).
\]
For $r=1$ this is immediate.
The extra factor in that theorem is bounded by an absolute
constant times one plus the largest alternating degree or Lie rank
among the factors, hence by $O(1+\log n)$. Since $r\le\log_2 n$
and $D_*=n^{o(1)}$ by Lemma~\ref{lem:simple}, the directed diameter
is $n^{o(1)}$ by Lemma~\ref{lem:directed}. For the assertion about
$D_*$, fix $\varepsilon>0$ and use $D(S_i)\le |S_i|^\varepsilon$
above a fixed order. Below that order the diameters are bounded.

Equations \eqref{eq:sum}, \eqref{eq:regular} and \eqref{eq:prod}
give the first bound in \eqref{eq:semisimple}. For a bound uniform
even in small factors, Fulman and Guralnick
\cite[Proposition~5.3]{FG} prove that $k(S)\le |S|^{0.41}$ for
every finite almost simple group $S$. In particular,
\[
       a(S_i)\le \sqrt{|S_i|k(S_i)}\le |S_i|^{141/200}.
\]
The absence of a constant in this inequality matters when a small
factor occurs many times.

For growing factors we use the complex degree sum, whose product
formula \eqref{eq:prod} avoids any multiplicativity assumption
on $c(G)$. Lemma~\ref{lem:simple} gives
$a(S_i)\le C|S_i|^{2/3}$ for an absolute constant $C$. If the
smallest order tends to infinity, then
$r/\log n\le1/\log(\min_i|S_i|)=o(1)$, so $C^r=n^{o(1)}$.
When there are no factors of type $A_1$ we can use $5/8$ in
place of $2/3$, again by Lemma~\ref{lem:simple}.
For alternating factors use $a(S_i)\le |S_i|^{1/2+o(1)}$ uniformly
as the least order tends to infinity.
\end{proof}

\subsection{Powers of a fixed group}
For the next result one can dispense with the classification of
finite simple groups. We include the diameter argument to make
this independence explicit.

\begin{proposition}\label{prop:fixed}
Fix a finite nonabelian group $H$. For $G=H^r$ we have
\[
   \rt(\A)\ll_H n^{1+\alpha(H)}(\log n)^{O_H(1)},\qquad
   \alpha(H)=\frac{\log a(H)}{\log |H|}<1 .
\]
\end{proposition}

\begin{proof}
It suffices to prove that $D(H^r)$ is bounded by a polynomial
in $r$ for every fixed finite $H$. Indeed, an inverse letter in
$H^r$ can be written using at most $\exp(H)-1$ positive copies
of that letter, where $\exp(H)$ is the exponent of $H$. The
assertion then follows from \eqref{eq:regular}, \eqref{eq:prod}
and \eqref{eq:sum}.

We argue by induction on $|H|$. The trivial group is immediate.
For $H$ cyclic of prime order, a basis contained in the generators
gives the bound $O_H(r)$.

Suppose that $H$ is nonabelian simple and $r\ge2$. Fix a
coordinate $i$. For each $j\ne i$ choose a word nontrivial in
coordinate $i$ and trivial in coordinate $j$. Its length may be
taken at most $|H|^2-1$, since the projection onto the pair of
coordinates generates $H^2$.

Given two such words with nontrivial values $x,y$ at $i$, there
is a conjugate of $y$ which fails to commute with $x$. Otherwise
$x$ would centralize the normal closure of $y$, which is $H$.
Realize the conjugating element in coordinate $i$ by a word of
length at most $|H|-1$. The commutator of the first word with the
conjugated second word is nontrivial at $i$ and trivial wherever
either word was trivial. If both lengths were at most $L$, the
new length is at most $4L+4|H|$.

Combine the $r-1$ words in a balanced binary tree, duplicating
leaves to reach a power of two. After at most
$\lceil\log_2(r-1)\rceil$ rounds the length is $O_H(r^2)$. The
resulting word is supported at $i$ alone. Its conjugates generate
the $i$th factor, so at most $|H|-1$ such conjugates and their
inverses suffice to prescribe that coordinate. Multiplying the
words for all coordinates gives $D(H^r)=O_H(r^3)$. The case
$r=1$ is immediate.

For the induction step let $J$ be a nontrivial proper normal
subgroup of $H$. Take a symmetric generating set $B$ of $H^r$.
Write $D_0=D((H/J)^r)$ and choose representatives $u_x$ for the
quotient of length at most $D_0$, with $u_1=1$. The elements
\[
                  u_x b u_{x\bar b}^{-1}\qquad (b\in B)
\]
generate $J^r$, where $\bar b$ is the image of $b$ in the
quotient. This follows by inserting representatives at successive
prefixes of a word in the kernel. They have length at most
$2D_0+1$. Hence
\[
            D(H^r)\le D_0+(2D_0+1)D(J^r),
\]
a polynomial bound by induction.
\end{proof}

For instance, $a(S_3)=1+1+2=4$, giving exponent
$1+\log_6 4+o(1)$ for $S_3^r$. For an abelian group $a(H)=|H|$,
so the same calculation gives no power saving. If $H$ is nonabelian,
$a(H)<|H|$ since at least one degree exceeds one and the squared
degrees sum to $|H|$.

\section{Fourier zeros and cyclic quotients}\label{sec:abelian}

From now through Section~\ref{sec:sum} the group $G$ is abelian,
written additively, and acts regularly. Write
$\T=\R/\Z$, $\Gdual=\operatorname{Hom}(G,\T)$ and
$\charact{x}=\exp(2\pi i x)$. For $S\subseteq G$ put
\[
               \widehat{\one_S}(\chi)=\sum_{x\in S}\charact{\chi(x)} .
\]
Let $\cyc$ be the family of nontrivial cyclic subgroups of
$\Gdual$. For $H\in\cyc$ define
\[
 H^\perp=\bigcap_{\chi\in H}\ker\chi,\qquad
 G_H=G/H^\perp,\qquad
 \Delta_H=\diam^+(G_H,A_H),
\]
where $A_H$ is the image of $A$ and the superscript denotes
directed diameter. If $\chi$ generates $H$, its image identifies
$G_H$ with the cyclic group of order $|H|$ in $\T$.

Let $\zeros(S)$ consist of those $H$ for which
$\widehat{\one_S}(\chi)=0$ for one generator $\chi$ of $H$.
The other generators give Galois conjugates of this sum, so it
then vanishes for all of them. Put
\begin{equation}\label{eq:w}
                  w_H=\min\{\varphi(|H|),1+\Delta_H\},
       \qquad W(G,A)=\sum_{H\in\cyc}w_H .
\end{equation}

\begin{proposition}\label{prop:zero}
For every nonempty proper subset $S$ of $G$,
\begin{equation}\label{eq:zero}
             e(S)\le 1+\Delta(S)+\sum_{H\in\zeros(S)}w_H .
\end{equation}
If $G$ is an abelian $p$-group and $p\nmid |S|$, the sum is empty.
Consequently for an abelian $p$-group,
\begin{equation}\label{eq:pcount}
 \rt(\A)\le 1+(n-2)(1+\Delta)
                +\left\lfloor\frac{n-1}{p}\right\rfloor W(G,A).
\end{equation}
\end{proposition}

\begin{proof}
The rows $(\charact{\chi(x)})_{x\in G}$ for $\chi\in\Gdual$ form
an eigenbasis for translations. The row indexed by $\chi$ pairs
with $\one_S$ to give $\widehat{\one_S}(\chi)$. Its pairing with
any translate of $\one_S$ differs by a nonzero scalar. Since each
character occurs once, the complexification of $K_S$ is the sum
of just the nontrivial character lines on which this pairing
vanishes.

For $H=\langle\chi\rangle$ of order $t$, the rational module
corresponding to the generators of $H$ is $\Q(\zeta_t)$, with
$\zeta_t=\charact{1/t}$ and $g$ acting by multiplication by
$\charact{-\chi(g)}$. Some $g$ acts by multiplication by $\zeta_t$,
so a rational invariant subspace is stable under multiplication
by the whole field. This proves irreducibility. Under the complex
embeddings of the field we obtain precisely the lines indexed by
the generators of $H$. Equivalently, the map taking a row
$(c_x)_{x\in G}$ to
$\sum_x c_x\charact{-\chi(x)}$ is the corresponding rational
Fourier projection onto this field. Taking one such map for each
$H$, together with the coordinate sum, is an isomorphism, as is
seen after complexification. The kernel of the action on this
factor is $H^\perp$ and the dimension is $\varphi(t)$. Thus
$\wt(K_S)=\sum_{H\in\zeros(S)}w_H$ over $\Q$.
Theorem~\ref{thm:weight} gives \eqref{eq:zero}. We will often use the
uniform bound $\Delta(S)\le\Delta$.

If $t=p^j$ with $j\ge1$, reduction modulo $1-\zeta_t$ sends each
summand in $\widehat{\one_S}(\chi)$ to one. The residue ring is
$\F_p$ since $\Phi_{p^j}(1)=p$, where $\Phi_t$ is the $t$th
cyclotomic polynomial. Vanishing therefore forces $p\mid |S|$.
There are $\lfloor(n-1)/p\rfloor$ multiples of $p$ between $2$
and $n-1$, which gives \eqref{eq:pcount} by \eqref{eq:sum}.
\end{proof}

\begin{example}
Take an affine line $S$ in $\F_p^2$. Of the $p+1$ lines in the
dual plane, one annihilates the direction of $S$. On this dual
line the Fourier sum has absolute value $p$. On every other line
the sum vanishes at every nonzero character. Thus $\zeros(S)$
has $p$ members. Removing a single point from $S$ makes
$\zeros(S)$ empty.
\end{example}

The dimension terms in \eqref{eq:w} give
$W(G,A)\le\sum_{H\in\cyc}\varphi(|H|)=n-1$.
For $\F_p^d$ with fixed $d\ge2$, this and \eqref{eq:pcount} already
give $\rt(\A)\ll_d n^{2-1/d}$, since $\Delta\le d(p-1)$.
To improve the bound on $W(G,A)$, we now estimate how often a
cyclic quotient can have large directed diameter.

\section{Mean diameter of cyclic quotients}\label{sec:mean}

Write the invariant factor decomposition of $G$ in the form
\[
       G=C_{N_1}\times\cdots\times C_{N_r},\qquad
       N_{j+1}\mid N_j,\qquad N_1=N,\quad N_r\ge2 .
\]
Fix $2\le d\le r$. For $t>1$ dividing $N$, set
\[
  T_t=\Gdual[t]=\{\chi:t\chi=0\},\qquad
  t_j=\gcd(t,N_j),\qquad M=\prod_{j=1}^d t_j .
\]
In particular $t_1=t$ and $t\le M\le t^d$. Give $T_t$ the uniform
probability measure. Define a random variable by
\[
 D_\chi=
 \begin{cases}
   \Delta_{\langle\chi\rangle},&\ord\chi=t,\\
   0,&\ord\chi<t.
 \end{cases}
\]
We use this convention to keep the probability of exact order
in the sum over all characters.

\begin{theorem}\label{thm:mean}
For every generating set $A$ and every $L\ge t^{1/d}$,
\begin{equation}\label{eq:tail}
  \Pr_{\chi\in T_t}\{D_\chi>C_d L\}
           \ll_d \frac{t^{d+1}}{M L^d}.
\end{equation}
Consequently
\begin{equation}\label{eq:mean}
 \E_{\chi\in T_t}D_\chi\ll_d
             \left(\frac{t^{d+1}}M\right)^{1/d}.
\end{equation}
For $G=C_N^d$ the mean directed diameter of the cyclic quotients
of order $t$, counted once per kernel, is $O_d(t^{1/d})$.
\end{theorem}

For the coordinate generators of $C_N^d$ the last estimate has the
correct order. Words of length at most $L$ give at most $(L+1)^d$
sums, so every quotient of order $t$ has diameter at least
$t^{1/d}-1$. For general $A$ we cannot simply choose a basis from
the given generators. In $C_6^2$, for example, the four elements
\[
                 (2,0),\ (3,0),\ (0,2),\ (0,3)
\]
generate, although none has order six.

\subsection{Choosing short sums}
We shall construct a probability measure supported on sums of at
most $O_d(L)$ prescribed steps in $\chi(G)$. If more than half of
$\chi(G)$ occurs in the support, then every element is a sum of
two support elements. To estimate the probability of the opposite
event we need to count characters that are nearly trivial on
certain generators.

A list of elements generating a finite abelian group can be formed
by adjoining at each step an element outside the subgroup generated
so far. If $P_i$ denotes the subgroup after $i$ steps, then the
index $q_i=[P_i:P_{i-1}]$ is at least two. It is the order of
the new element modulo its predecessors. We use two such lists,
each lifted to letters of $A$.
\begin{enumerate}
\item Project $G$ onto $P=\prod_{j=1}^d C_{t_j}$ by reducing the
first $d$ coordinates. Choose a list generating $P$ once and for
all. The product of its indices is $M$.
\item For each $\chi$ of order $t$, fix a list generating
$\chi(G)$ from the steps $\chi(a)$, $a\in A$. This list depends
only on $\chi$. The product of its indices is $t$.
\end{enumerate}
In the concatenated lists denote a letter by $a_i$ and its index
in its own list by $q_i$. Repeated occurrences count separately.
Assign to each occurrence the weight
\begin{equation}\label{eq:lambda}
 T=t^{1/(4d)},\qquad
 \lambda_i=
 \begin{cases}
       1,&q_i\ge T,\\
       T^{-1},&q_i<T .
 \end{cases}
\end{equation}
There are at most $(d+1)\log_2 t$ occurrences in all. At most
$4d(d+1)$ have $q_i\ge T$, since the product of all indices is
at most $t^{d+1}$. It follows that
\begin{equation}\label{eq:mass}
        \sum_i\lambda_i\le 4d(d+1)+(d+1)T^{-1}\log_2 t\ll_d 1 .
\end{equation}
Thus assigning an interval of length about $L\lambda_i$ to each
letter costs only $O_d(L)$ in total, even if the number of
letters is unbounded.

For $1\le k<t$ put $u=t/\gcd(k,t)$ and write
$\|x\|_{\T}$ for distance to zero in $\R/\Z$. When $\ord\chi=t$,
set
\[
                 R_k(\chi)=\max_i\lambda_i\|k\chi(a_i)\|_{\T}.
\]
The second list ensures that this maximum is positive.

\begin{lemma}\label{lem:small}
If $0<x\le x_0=1/(4T^2)$, then for each $1\le k<t$,
\begin{equation}\label{eq:small}
 \Pr_{\chi\in T_t}\{\ord\chi=t,\ R_k(\chi)\le x\}
                      \le 4^d\,\frac{t^d}{M}\,x^d .
\end{equation}
\end{lemma}

\begin{proof}
Consider an element of the event in \eqref{eq:small}. In the second
list take the first occurrence for which $k\chi(a_i)\ne0$. Since
$q_i\chi(a_i)$ lies in the subgroup generated by its predecessors,
$q_i k\chi(a_i)=0$. If $q_i<T$, then
\[
           \lambda_i\|k\chi(a_i)\|_{\T}
                 \ge\frac{1}{Tq_i}>T^{-2},
\]
which is impossible. This occurrence has weight one. Its value is
a nonzero element of $\frac1u\Z/\Z$, so $x\ge1/u$.

We may now suppose $x\ge1/u$. Enlarge the event by dropping
the order condition and all constraints from the second list.
Only the fixed first list remains. Fix the last $r-d$ components
of $\chi$ and let its first $d$ components vary uniformly in
$\widehat P$. The vector of values $(k\chi(a_i))_i$ on the first
list is uniform on a coset of a subgroup $V$ of size
\begin{equation}\label{eq:Mprime}
      M'=\prod_{j=1}^d\frac{t_j}{\gcd(t_j,k)}
           \ \ge\ M(u/t)^d .
\end{equation}
Indeed, the fixed components contribute a translation. Evaluation
on the first list is injective on $\widehat P$, and multiplication
by $k$ has image of the stated size. We also used
$\gcd(t_j,k)\le t/u$.

Let $V_i$ consist of the vectors in $V$ whose first $i$
coordinates vanish, with $V_0=V$. Given any feasible prefix
of length $i-1$, the remaining choices form a coset of $V_{i-1}$.
The $i$th coordinate is therefore uniform on a coset of a
subgroup of $\frac1u\Z/\Z$ of order $m_i=[V_{i-1}:V_i]$.
The $m_i$ possible values are equally spaced. We have
\[
                  m_i\mid q_i,\qquad m_i\le u,\qquad
                  \prod_i m_i=M'.
\]
For the divisibility, multiply the projected $i$th generator by
$q_i$ and express the result in its predecessors. Any difference
vanishing on the prefix then vanishes on this multiple.
The product telescopes since the last subgroup is trivial.

If $q_i<T$, the allowed arc has length $2xT<1/q_i$, so at most
one value remains. For $q_i\ge T$ the same holds when $2xm_i<1$.
In the remaining coordinates the number of choices is at most
$1+2xm_i\le4xm_i$. Let $h$ be the number of these remaining
coordinates.

If $h\ge d$, the surviving fraction is at most
$(4x)^h\le(4x)^d$. If $h<d$, there are at most
$(4xu)^h\le(4xu)^d$ surviving vectors, since $xu\ge1$.
Dividing by $M'$ and using \eqref{eq:Mprime} proves
\eqref{eq:small} in the latter case as well. The bound is
independent of the components fixed at the start.
\end{proof}

\subsection{From Fourier coefficients to a covering}

\begin{proof}[Proof of Theorem~\ref{thm:mean}]
For each $\chi$ of order $t$ and each occurrence in the two lists,
take an independent random integer $X_i$ uniform on
$\{0,\ldots,\lfloor L\lambda_i\rfloor\}$. Take $2d$ independent
copies of the sum $\sum_i X_i\chi(a_i)$ and let $\mu$ be the law
of their sum on $\chi(G)=\frac1t\Z/\Z$. All the coefficients
$X_i$ are nonnegative. In particular, by \eqref{eq:mass} each
point of $\supp\mu$ is attained by a word of length at most
$c_d L$ for some constant $c_d$.

Write $\widehat\mu(k)=\sum_y\mu(y)\charact{ky}$. For $\theta\ne0$
in $\T$ and an integer $b\ge0$, the geometric series gives
\[
  \left|\frac{1}{b+1}\sum_{j=0}^b\charact{j\theta}\right|
        \le \min\left\{1,\frac{1}{2(b+1)\|\theta\|_{\T}}\right\}.
\]
Take the occurrence attaining $R_k$, use
$\lfloor L\lambda_i\rfloor+1\ge L\lambda_i$ and bound the other
factors by one. Independence gives
\begin{equation}\label{eq:geometric}
                |\widehat\mu(k)|^2
              \le\min\{1,(2L R_k)^{-4d}\}\qquad(1\le k<t).
\end{equation}

In the next expectation we set the integrand to zero off the event
$E_t=\{\ord\chi=t\}$. We claim that
\begin{equation}\label{eq:moment}
     \E_{\chi\in T_t}\bigl[\one_{E_t}|\widehat\mu(k)|^2\bigr]
                            \ll_d \frac{t^d}{M L^d}.
\end{equation}
On $R_k\le x_0$ divide the range into $R_k\le 1/L$ and the
intervals $2^j/L<R_k\le 2^{j+1}/L$, $j\ge0$, truncating each
at $x_0$. Lemma~\ref{lem:small} and \eqref{eq:geometric} bound
the contribution by
\[
   \frac{4^d t^d}{M L^d}
        \left(1+\sum_{j\ge0}2^{(j+1)d}2^{-4d(j+1)}\right).
\]
On $R_k>x_0$ the contribution is at most
$(2Lx_0)^{-4d}\ll_d t^2L^{-4d}\le L^{-d}$, up to a constant
depending only on $d$, since $L^d\ge t$. This proves
\eqref{eq:moment}.

Put $B=\supp\mu$. If $|B|>t/2$, then $B$ meets $y-B$ for every
$y\in\chi(G)$, so $B+B=\chi(G)$ and $D_\chi\le 2c_d L$. If
$|B|\le t/2$, Parseval and Cauchy--Schwarz give
\[
     \sum_{k=1}^{t-1}|\widehat\mu(k)|^2
            =t\sum_y\mu(y)^2-1\ge t/|B|-1\ge1 .
\]
Sum \eqref{eq:moment} over $1\le k<t$ to obtain \eqref{eq:tail}
with $C_d=2c_d$. Set $L_0=(t^{d+1}/M)^{1/d}\ge t^{1/d}$.
Integration of the tail bound yields
\[
    \E D_\chi\ll_d L_0+\int_{L_0}^{\infty}(L_0/L)^d\,dL
                       \ll_d L_0 ,
\]
since $d>1$.

For $G=C_N^d$ we have $M=t^d$. The proportion of elements of
exact order $t$ in $T_t$ is
$\prod_{p\mid t}(1-p^{-d})\ge1/\zeta(d)$, by the Chinese
remainder theorem. Conditioning on $E_t$ therefore changes the
bound by at most a constant depending on $d$. Each kernel occurs
$\varphi(t)$ times, once for each isomorphism from the quotient to
$\frac1t\Z/\Z$. This proves the last assertion.
\end{proof}

\begin{remark}\label{rem:moment}
The same integration proves, for $0<s<d$, that
$\E D_\chi^s\ll_{d,s}L_0^s$. The tail bound controls the
contribution of large diameters to the mean. A median bound
alone would not suffice for the sum in \eqref{eq:w}.
\end{remark}

\subsection{Large diameters for the coordinate generators}
For a prime quotient the upper tail in Theorem~\ref{thm:mean} has
a matching lower bound throughout a range of lengths. In this
subsection take $G=\F_p^d$ with the coordinate generators. Give
the $p^{d-1}+\cdots+p+1$ lines $H$ in the dual space equal weight.

For this distribution the upper bound in \eqref{eq:sharp} also
follows from the proof of \cite[Theorem~1]{Amir}. Indeed, a
uniform $d$-tuple of steps in $C_p$, conditioned to be nonzero,
induces the uniform distribution on the lines. Their second
moment estimate gives $\Pr\{D>2dL\}\ll_d p/L^d$ for the directed
diameter $D$. Conditioning changes the bound by a bounded factor.
Every generating set of $\F_p^d$ contains a basis, so the same
upper bound holds for such sets by discarding the other steps.
Over $\Z/p^a\Z$ a generating set still contains a basis, by
reduction modulo $p$ and the determinant criterion. The example
in $C_6^2$ shows why the reduction can fail for general $N$.

\begin{proposition}\label{prop:tail}
For $d\ge2$ and $p^{1/d}\le L\le p/4$,
\begin{equation}\label{eq:sharp}
                   \Pr_H\{\Delta_H>L\}\asymp_d p/L^d .
\end{equation}
Consequently, for fixed $d$ and $s>0$, as $p\to\infty$,
\[
       \E_H\Delta_H^s\asymp_{d,s}
        \begin{cases}
          p^{s/d},&s<d,\\
          p\log p,&s=d,\\
          p^{s-d+1},&s>d .
        \end{cases}
\]
\end{proposition}

\begin{proof}
Conditioning \eqref{eq:tail} on nonzero characters and rescaling
$L$ gives the upper bound. For $L<C_d p^{1/d}$ the trivial
bound one suffices.

Identify a character with its coefficient vector in $\F_p^d$.
Set $h=\lfloor p/(2L)\rfloor$ and consider the box
$B=\{1,\ldots,h\}^d$. If a line contains a vector in $B$, take
this representative to identify the quotient with $C_p$. Every
sum of at most $L$ steps is represented by an integer between
zero and $Lh\le p/2$, so it misses $p-1$. We shall show that at
least $c_d h^d$ lines meet $B$. As $h\asymp p/L$, division by the
number of lines will give \eqref{eq:sharp}.

If $d=2$, then $h^2<p$. Two vectors in $B$ on the same line
modulo $p$ have determinant zero over the integers, since its
absolute value is less than $p$. The pairs with coprime coordinates
therefore belong to distinct lines, as in the proof of
\cite[Lemma~4]{Amir}. There are at least
$h^2(1-\sum_{j\ge2}j^{-2})$ such pairs.

Suppose $d\ge3$. For $k\in\F_p^\times$ put
\[
     \Lambda_k=\{(a,b)\in\Z^2:b\equiv ka\pmod p\},\qquad
     r_k=|\Lambda_k\cap\{1,\ldots,h\}^2|.
\]
Let $w$ be a shortest nonzero vector of $\Lambda_k$ in the
supremum norm, and let $\lambda_k$ be its length. If $r_k>0$
then $\lambda_k\le h$. For each point $x$ counted by $r_k$, the
determinant $\det(w,x)$ is a multiple of $p$ of absolute value at
most $2h\lambda_k$. Points giving the same determinant lie on one
line and are separated by at least $\lambda_k$ in the supremum
norm. Hence
\[
       r_k\ll(1+h\lambda_k/p)(1+h/\lambda_k)
            \ll h/\lambda_k+h^2/p\qquad (r_k>0).
\]
For $1\le u\le h<p$, there are $O(u^2)$ values of $k$ for
which $\lambda_k\le u$. Indeed, any corresponding shortest vector
has nonzero first coordinate modulo $p$ and determines $k$.
Summing over dyadic ranges gives
$\sum_{\lambda_k\le h}\lambda_k^{-d}\ll_d 1$ since $d>2$.

Two vectors in $B$ on the same line differ by a unique nonzero
scalar modulo $p$. Counting such ordered pairs coordinate by
coordinate gives
\[
  \sum_H |H\cap B|^2=\sum_{k\in\F_p^\times}r_k^d
       \ll_d h^d+\frac{h^{2d}}{p^{d-1}}\ll_d h^d,
\]
where the last inequality follows from $L\ge p^{1/d}$. Since
$\sum_H|H\cap B|=h^d$, Cauchy--Schwarz proves the claim.

For the moments use
$\E_H\Delta_H^s=s\int_0^{p} L^{s-1}\Pr_H\{\Delta_H>L\}\,dL$.
On $[p^{1/d},p/4]$ the integral is comparable, up to constants
depending on $d,s$, to
$p\int_{p^{1/d}}^{p/4} L^{s-d-1}\,dL$. This gives the three
lower bounds. The same upper tail holds up to $p$ and the
contribution below $p^{1/d}$ is at most $p^{s/d}$.
\end{proof}

\section{Summing over the quotients}\label{sec:sum}

Keep the notation of Section~\ref{sec:mean} and put
\[
               B_d(t)=\prod_{j=2}^d t_j,\qquad
               B=B_d(N)=N_2\cdots N_d .
\]
Then $M=t B_d(t)$. Each cyclic subgroup of order $t$ has
$\varphi(t)$ generators, so \eqref{eq:mean} gives
\begin{align}
    \sum_{\substack{H\in\cyc\\|H|=t}} w_H
       &\le \frac{|T_t|}{\varphi(t)}
               \bigl(\Pr(E_t)+\E D_\chi\bigr) \notag\\
       &\ll_d |T_t|\,\frac{t}{\varphi(t)} B_d(t)^{-1/d}.
                                                     \label{eq:order}
\end{align}
Since $|T_t|=\prod_{j=1}^r t_j$, we have
$|T_t|/n\le(t/N)B_d(t)/B$. Summing \eqref{eq:order} now yields
\begin{equation}\label{eq:total}
 W(G,A)\ll_d \frac{n}{B^{1/d}}\!
     \sum_{\substack{t\mid N\\t>1}}\frac{t}{N}\frac{t}{\varphi(t)}
             \left(\frac{B_d(t)}B\right)^{1-1/d}.
\end{equation}

\begin{corollary}\label{cor:unequal}
For every $2\le d\le r$ the regular action satisfies
\[
        \rt(\A)\ll_d \frac{n^2}{(N_2\cdots N_d)^{1/d}}
                         \left(\frac N{\varphi(N)}\right)^2 .
\]
In particular, if $N_2\ge n^\eta$ for a fixed $\eta>0$, then
$\rt(\A)\le n^{2-\eta/2+o(1)}$.
\end{corollary}

\begin{proof}
In \eqref{eq:total} use $B_d(t)\le B$,
$t/\varphi(t)\le N/\varphi(N)$ and
\[
          \sum_{t\mid N}t/N=\sum_{k\mid N}1/k
             \le\prod_{p\mid N}(1-p^{-1})^{-1}
             =N/\varphi(N).
\]
To bound $\Delta$, choose a generating list as in
Section~\ref{sec:mean}, now for $G$ itself. Its successive indices
$s_i$ satisfy $2\le s_i\le N$ and $\prod_i s_i=n$. Taking coset
representatives in reverse order of the list gives
\[
        \Delta\le\sum_i(s_i-1)\le\frac{N-1}{\log N}\log n ,
\]
since $(x-1)/\log x$ is increasing for $x>1$. With $y=n/N\ge B$
we get
\[
              1+\Delta\ll N(1+\log y)\ll_d n/B^{1/d}.
\]
Now use \eqref{eq:zero} and \eqref{eq:sum}. The last assertion
follows by taking $d=2$ and using $N/\varphi(N)=N^{o(1)}$.
Indeed for each $\varepsilon>0$ one has
$(1-1/p)^{-1}\le p^\varepsilon$ outside a finite set of primes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:abelian}]
Here $B_d(t)=t^{d-1}$, so the power of $t/N$ in \eqref{eq:total}
is $1+(d-1)(1-1/d)=d-1+1/d>1$. Thus
\[
   W(G,A)\ll_d N^{d-1+1/d}\frac{N}{\varphi(N)}
                   \sum_{k\mid N} k^{-(d-1+1/d)}
          \ll_d N^{d-1+1/d}\frac{N}{\varphi(N)} .
\]
We also have $\Delta\le d(N-1)$. Equations \eqref{eq:zero}
and \eqref{eq:sum} give \eqref{eq:mainab}. If $N=p^a$, then
$N/\varphi(N)\le2$. Use \eqref{eq:pcount} to obtain
\eqref{eq:mainp}.
\end{proof}

\subsection{The cost of maximizing at each cardinality}
Let $A_0$ consist of the $d$ coordinate generators of $C_N^d$.
Replace $\Delta(S)$ by $\Delta$ in \eqref{eq:zero} and insert
the resulting bound into \eqref{eq:sum}. This gives
$\rt(\A)\le\mathcal B(N,d)$, where
\begin{equation}\label{eq:costsum}
 \mathcal B(N,d)=1+(n-2)(1+\Delta)
        +\sum_{j=2}^{n-1}\max_{|S|=j}\sum_{H\in\zeros(S)}w_H ,
\end{equation}
with $n=N^d$ and $\Delta=d(N-1)$. Different sets may attain the
maxima at different cardinalities.
\begin{proposition}\label{prop:limit}
For $d\ge2$ and the coordinate generators,
\[
 \mathcal B(N,d)\asymp_d
 \begin{cases}
   nN+p^{-1}nN^{d-1+1/d},& N \text{ a power of }p,\\[2pt]
   \dfrac{N}{\varphi(N)}\, nN^{d-1+1/d},
                     & N \text{ divisible by two distinct primes}.
 \end{cases}
\]
For each fixed prime $p$ we also have
$\mathcal B(p,d)\asymp_p n^2$ as $d\to\infty$.
\end{proposition}

\begin{proof}
The upper bounds for fixed $d$ were proved in the course of
Theorem~\ref{thm:abelian}. For a lower bound, each cyclic subgroup
$H$ of order $N$ has
\[
             w_H\ge \min\{\varphi(N),N^{1/d}\}
                       \ge 2^{-1/2}N^{1/d}.
\]
The first inequality follows by counting sums in the coordinate
generators as in Section~\ref{sec:mean}. For the second, write
$\varphi(N)^2/N$ as a product of local factors
$\ell^{a-2}(\ell-1)^2$ for $\ell^a\Vert N$. All are at least one
except possibly the factor $1/2$ at $2$.

If $N=p^a$, let $P$ be the subgroup of order $p$ on the first
coordinate axis. For every $j$ divisible by $p$, take $S$ to be
a union of $j/p$ cosets of $P$. A character nontrivial on $P$
sums to zero on every such coset. There are $(1-1/p)n$ such
characters, all of order $N$. They generate
$(1-1/p)n/\varphi(N)=N^{d-1}$ distinct cyclic subgroups.
There are $n/p-1$ eligible cardinalities in \eqref{eq:costsum}.
Adding the term involving $\Delta$ proves the first estimate.

Now let $p,q$ be distinct primes dividing $N$, and let $P,Q'$
be the subgroups of orders $p,q$ on the first coordinate axis.
Put $J=P+Q'$. For each integer $n/4\le j\le n/2$, choose
$0\le a<q$ with $ap\equiv j\pmod q$ and set $b=(j-ap)/q$.
We have $b\ge0$ since $j\ge n/4\ge pq$. In one coset of $J$
take $a$ distinct cosets of $P$. In the remaining cosets of $J$
take $b$ distinct cosets of $Q'$. There is room, since
$bq\le n/2\le n-pq$. Their disjoint union $S$ has size $j$.

Every character nontrivial on both $P$ and $Q'$ sums to zero on
$S$. By the Chinese remainder theorem, the number of such
characters of order $N$ is
\[
    n(1-1/p)(1-1/q)
       \prod_{\substack{\ell\mid N,\ \ell\ {\rm prime}\\
                         \ell\ne p,q}}(1-\ell^{-d})
                 \gg n .
\]
Indeed at $p$ and $q$ the first coordinate must be a unit, and
at each other prime at least one coordinate must be a unit.
The bound is uniform since $d\ge2$. Dividing by $\varphi(N)$
and using the lower bound for $w_H$ at each of these
$\gg n$ cardinalities gives the second estimate.

Finally, when $N=p$ is fixed, the coset construction alone gives
$\mathcal B(p,d)\ge(n/p-1)n/p$ since every weight is at least
one. Conversely $W(G,A_0)\le n-1$ and $\Delta\le n-1$ give
$\mathcal B(p,d)\ll n^2$.
\end{proof}

The lower bounds in Proposition~\ref{prop:limit} concern the
expression \eqref{eq:costsum}. A particular automaton may admit
much shorter extensions, and a sequence of extensions may skip
many cardinalities. In particular the argument leaves open how
much the exponent $13/9$ can be reduced by choosing successive
extensions together.

\subsection{An exact evaluation in dimension three}
For the coordinate generators of $\F_p^3$ let $W=W(G,A_0)$ and
$M_0=1+(p^3-2)(3p-2)$. There are $p^2-1$ proper positive
cardinalities divisible by $p$. At these cardinalities one may use
the bound $p^3$ from \cite[Theorem~1.1]{Thompson} or the bound
$3p-2+W$ from Proposition~\ref{prop:zero}. At every other
cardinality $3p-2$ suffices, as in \cite[Lemma~3]{Su}. This gives
\[
 R_0=M_0+(p^2-1)(p^3-3p+2),\qquad R_1=M_0+(p^2-1)W.
\]

Identify $\cyc$ with the points of the dual projective plane
$\mathrm{PG}(2,p)$. A projective line consists of the points in a
two-dimensional subspace of the dual. Order the weights as
$w_{(1)}\le\cdots\le w_{(p^2+p+1)}$, and let
\[
 c=w_{(1)},\qquad s_0=\sum_{i=1}^{p+1}w_{(i)},\qquad
 m=\min_{\text{lines }\ell}\sum_{H\in\ell}w_H .
\]

\begin{proposition}\label{prop:plane}
For the coordinate generators of $\F_p^3$,
\[
 \mathcal B(p,3)\le R_2:=R_1-(p^2-p)s_0-(p-1)c .
\]
If $3m\le(4p+5)c$, then
\begin{equation}\label{eq:plane}
        \mathcal B(p,3)=R_1-(p^2-p)m-(p-1)c .
\end{equation}
\end{proposition}

\begin{proof}
For $S$ with $2\le |S|=j<p^3$ write $D=\cyc\setminus\zeros(S)$.
The saving over $W$ in \eqref{eq:costsum} is $\sum_{H\in D}w_H$.
Since $\one_S$ is nonconstant, Fourier inversion gives $D\ne\varnothing$.
When $p^2\mid j$ the minimum saving is $c$. Indeed, take $j/p^2$
cosets of the kernel of a character of minimum weight. Only its
projective point can belong to $D$.

Suppose $p\mid j$ and $p^2\nmid j$. Work in $\F_p$ and put
$\alpha=j/p\bmod p$, so $\alpha\ne0$. For each projective point
$H$ set
\[
      f(H)=\alpha-|S\cap H^\perp|\pmod p,\qquad B=\supp f .
\]
If $H\notin D$, Fourier inversion on $G/H^\perp$ gives exactly
$j/p$ elements of $S$ in each coset. Thus $B\subseteq D$.
Every projective line $\ell$ satisfies
\begin{equation}\label{eq:linesum}
                  \sum_{H\in\ell} f(H)=\alpha
                  \quad\text{in }\F_p .
\end{equation}
Indeed, for each $x\in S$ the points of $\ell$ annihilating $x$
number either one or $p+1$. Their total over $x$ is congruent to
$j\equiv0\pmod p$.

It follows that $B$ meets all $p^2+p+1$ lines. As each point lies on
$p+1$ lines, $|B|\ge p+1$. Hence the saving is at least $s_0$.
There are $p^2-p$ cardinalities of this kind and $p-1$ proper
positive multiples of $p^2$. For $p\nmid j$ the Fourier zero set is
empty by Proposition~\ref{prop:zero}. This proves the first bound.

We claim that $B$ contains a line or $3|B|\ge4p+5$. Put $b=|B|$,
$B_1=\{H:f(H)=\alpha\}$ and $B_2=B\setminus B_1$.
If $B_2$ is empty, every line meets $B$ in one or $p+1$ points
by \eqref{eq:linesum}. The line through two points of $B$ lies in $B$.

Otherwise let $t$ count the lines meeting $B$ in just one point.
Such a point belongs to $B_1$. Counting incidences gives
\[
 2(p^2+p+1)-b(p+1)\le t\le |B_1|(p+1),
\]
so $|B_1|\ge 2p-b+2/(p+1)$ and hence $|B_1|\ge2p+1-b$. Fix $H\in B_2$. Each of the
$p+1$ lines through $H$ contains another point of $B$. At least
$2(p+1)-(b-1)$ of these lines contain exactly one other point
of $B$. Each such point belongs to $B_2$, since
$\alpha-f(H)\notin\{0,\alpha\}$. Hence $|B_2|\ge2p+4-b$.
Adding the two estimates proves the claim.

Under the stated condition, the weight of $D$ is at least $m$
in either case. A line of weight $m$ corresponds to a
two-dimensional subspace with common annihilator of order $p$.
Take $S$ to be a union of $j/p$ cosets of that annihilator. Its
nonzero Fourier directions lie on the chosen line, giving the
opposite inequality. This proves \eqref{eq:plane}.
\end{proof}

\begin{corollary}\label{cor:period}
Let $h\in\{1,2\}$. If $hc\le p-1$ and $3(m+hc)\le(4p+5)c$,
then for the coordinate generators of $\F_p^3$,
\begin{equation}\label{eq:orbitbound}
 \rt(\A)\le R_3(h):=\mathcal B(p,3)-\bigl(h(p^2-1)+p-1\bigr)c .
\end{equation}
\end{corollary}

\begin{proof}
Fix $j=|S|$ divisible by $p$ and use the sets $B$ (when
$p^2\nmid j$) and $D$ from the proof of Proposition~\ref{prop:plane}.
Retain $\Delta(S)$ in \eqref{eq:zero} and let $a$ be the dimension
of the span of $D$. Fourier inversion makes $S$ invariant under the
annihilator of this span. The images of the coordinate steps
in the quotient contain a basis of at most $a$ elements. Hence
\[
                   \Delta-\Delta(S)\ge (3-a)(p-1).
\]

If $a=3$, every projective line has at least two points of $D$
outside it. Indeed, suppose just one point lies outside. In dual
coordinates adapted to the line and this point, Fourier inversion
gives $\one_S(x,y,z)=u(x,y)+v(z)$. Each frequency block is
closed under negation, so $u$ and $v$ are real. Both are
nonconstant and the variables vary independently. Their sum
takes at least three values, a contradiction.

If $p^2\nmid j$, we gain at least $hc$ over
\eqref{eq:plane}. For $a\le2$ this follows from the diameter
saving. For $a=3$, if $B$ contains no line, use
$3|B|\ge4p+5$ to get weight at least $m+hc$. Otherwise the
line and two points outside it have weight at least $m+2c$.

If $p^2\mid j$, the gain is at least $(h+1)c$. For $a=1$ the
diameter saving alone is at least $2(p-1)$. For $a=2$ we save
$p-1$ in diameter and at least $c$ in weight beyond the single
point in \eqref{eq:plane}. For $a=3$ a line through two points of
$D$ leaves at least two more outside, so the weight is at least
$4c$. Summing the gains over $p^2-p$ and $p-1$ cardinalities,
respectively, proves \eqref{eq:orbitbound}.
\end{proof}

\begin{table}[htb]
\caption{Coordinate translations on $\F_p^3$. The column
$\mathcal B$ evaluates \eqref{eq:costsum}. The last column
bounds the reset threshold by \eqref{eq:orbitbound}.}\label{tab:example}
\centering
\small
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrr@{}}
\toprule
$p$ & $W$ & $c$ & $m$ & $R_0$ & $R_1$ & $R_2$ & $\mathcal B$ & $R_3(2)$\\
\midrule
11 & $658$     & 4 &  56 & $197\,200$       & $120\,160$     & $114\,840$     & $113\,960$     & $112\,960$\\
17 & $1\,876$  & 5 & 106 & $1\,641\,472$    & $780\,928$     & $756\,368$     & $752\,016$     & $749\,056$\\
29 & $6\,688$  & 6 & 223 & $22\,488\,256$   & $7\,690\,816$  & $7\,544\,488$  & $7\,509\,572$  & $7\,499\,324$\\
43 & $17\,114$ & 7 & 382 & $156\,791\,376$  & $41\,723\,808$ & $41\,167\,266$ & $41\,033\,622$ & $41\,007\,456$\\
\bottomrule
\end{tabular*}
\end{table}

For Table~\ref{tab:example}, represent each point by the vector
$v$ whose first nonzero coordinate is one. Breadth-first search
from zero in $C_p$ with steps the entries of $v$ gives the directed
diameter $D_v$ and weight $\min\{p-1,1+D_v\}$. Summing on the
lines $u\cdot v=0$ gives $m$. All four rows satisfy the hypotheses
of Corollary~\ref{cor:period} with $h=2$. At $p=43$ the saving
over \eqref{eq:costsum} is $26\,166$ letters. The bound holds
for every synchronizing completion of the coordinate translations.

\section{A transitive action on a subset}\label{sec:relative}

Let $C\subseteq Q$ have $m\ge2$ elements. Assume that each letter
in $A$ preserves $C$ and that the restrictions to $C$ generate a
transitive permutation group $G$. The letters may act arbitrarily
off $C$. Let $e$ be a word of length $s$ such that $Qe\subseteq C$.
Write $\Delta$ for the directed diameter of $G$ in the restricted
generators.
Define $\Delta(S)$ as in Section~\ref{sec:intro}, using only the
action on $C$.

Thompson \cite[Theorems~1.1 and~1.2]{Thompson} studies a regular
action on $C$ under the hypothesis that every word of a specified
length $s$ in the distinguished letters takes $Q$ into $C$.
He obtains $\rt(\A)\le(m-1)(n-1)+ms$. Here we need just one
such word, which may use any letters. Our estimate
depends on the representation on $C$ and on the length of this word.

Let $V_C$ be the space of zero-sum rows supported on $C$. For
$\varnothing\ne S\subsetneq C$ let $K_S\subset V_C$ be defined
using the action on $C$, and put
\[
          e_C(S)=\min\{|w|: |C\cap w^{-1}S|>|S|\}.
\]

\begin{theorem}\label{thm:relative}
Under the preceding hypotheses,
\begin{align}
    e_C(S)&\le n-m+s+\Delta(S)+\wt(V_C),\label{eq:relative}\\
    \rt(\A)&\le s+(m-1)\bigl(n-m+s+\Delta+\wt(V_C)\bigr).
                                                        \label{eq:relreset}
\end{align}
If the restriction of $e$ to $C$ belongs to $G$, then
\begin{equation}\label{eq:relfine}
      e_C(S)\le n-m+1+s+\Delta(S)+\wt(K_S).
\end{equation}
\end{theorem}

\begin{proof}
Let $c$ be the indicator row of $C$ in $Q$, and set $z_w=cP_w-c$.
Equations \eqref{eq:imb} still hold, since $cP_u=c$ for $u\in A^*$.
For each $g\in G$ choose $u_g\in A^*$ with $|u_g|\le\Delta(S)$
and $C\cap u_g^{-1}S=g^{-1}S$, taking $u_1$ empty. Since $Qe\subseteq C$,
the row $yP_e$ is supported on $C$ for every row $y$, as is
$z_e=cP_e-c$. Thus the action of $u_g$ outside $C$ does not affect
the pairings below. Since $z_e$ has sum zero, the mean of
$z_eP_{u_g}\one_S$ over $g$ is zero. If any term is nonzero, a positive term gives the
required extension $eu_g$. Henceforth all these terms vanish.

Write $V$ for the zero-sum rows on $Q$. The subspace
\[
 H=\{y\in V:yP_vP_eP_{u_g}\one_S=0
                      \text{ for every }v\in A^*,\ g\in G\}
\]
is invariant under $A$. It cannot contain all $z_w$. Indeed, if
$w$ resets $Q$ then $we$ sends $C$ to a single state in $C$, and
\[
      z_wP_e\one_S=z_{we}\one_S-z_e\one_S
                         \in\{m-|S|,-|S|\}.
\]

Let $\pi\colon V\to V/V_C$ be the projection. To each $A$-submodule
$L$ of $V$ assign the integer
\[
                 b(L)=\wt(L\cap V_C)+\dim\pi L.
\]
For nested submodules $L\subseteq L'$ we have an exact sequence
\[
 0\longrightarrow (L'\cap V_C)/(L\cap V_C)
 \longrightarrow L'/L\longrightarrow\pi L'/\pi L
 \longrightarrow 0.
\]
On the left use the weights \eqref{eq:cost} of the $G$-module
factors. On the right take the dimension of each simple factor.
Splicing composition series gives a series for $L'/L$ with total
weight $b(L')-b(L)$ in Lemma~\ref{lem:span}.

Starting with $L=0$, maintain an $A$-submodule $L\subseteq H$
spanned by rows $z_u$ with $|u|\le b(L)$. As in the proof of
Theorem~\ref{thm:weight}, some word $w_0$ of length at most
$b(L)+1$ gives $z=z_{w_0}\notin L$. Otherwise $L$ contains every
$z_a$ and is invariant under the whole alphabet, contrary to the
calculation for a reset word. Put
\[
                 L'=L+\Span\{zP_v:v\in A^*\}.
\]
If $z\in H$, then $L'\subseteq H$. Lemma~\ref{lem:span} applied
to $L'/L$ supplies spanning rows $zP_v=z_{w_0v}$ with
$|w_0v|\le b(L')$. Replace $L$ by $L'$ and repeat. Since the
dimension increases, we eventually have $z\notin H$.

For some $g$ the column $P_eP_{u_g}\one_S$ is then nonzero as a
functional on $L'/L$. By Lemma~\ref{lem:span} we can choose $v$
with $|v|\le b(L')-b(L)-1$ on which
$zP_vP_eP_{u_g}\one_S\ne0$. Hence
\[
               |w_0v|\le b(L')\le n-m+\wt(V_C).
\]
As $Qe\subseteq C$, the row $zP_vP_e$ belongs to $V_C$. Averaging
over $g$ gives a positive term. For each $g$ we have
\begin{equation}\label{eq:relpair}
 |C\cap(w_0ve u_g)^{-1}S|-|S|
     =zP_vP_eP_{u_g}\one_S+z_eP_{u_g}\one_S
     =zP_vP_eP_{u_g}\one_S.
\end{equation}
This proves \eqref{eq:relative}.

Suppose now that $e|_C\in G$. On $V_C$ the columns
$P_eP_{u_g}\one_S$ test all translates of $S$. Their common kernel
in $V_C$ is $K_S$, which is invariant under $A$. In particular
$H\cap V_C=K_S$.

Choose a shortest $v\in A^*$ for which
$zP_vP_eP_{u_g}\one_S\ne0$ for some $g$, and write $j=|v|$.
Let $v_i$ be its prefix of length $i$. We claim that the $j$
rows $zP_{v_i}$, $0\le i<j$, are independent modulo $L+V_C$.
Indeed, suppose that
\[
              y=\sum_{i=0}^{k}\beta_i zP_{v_i}\in L+V_C,
                    \qquad k<j,\quad\beta_k\ne0 .
\]
By minimality $y$ pairs to zero with every $P_eP_{u_g}\one_S$.
Write $y=y_1+y_2$ with $y_1\in L$ and $y_2\in V_C$. Since
$y_1\in H$, the row $y_2$ also annihilates these columns and
belongs to $K_S$. Thus $y\in H$. Write $v=v_k u$ and pair $yP_u$ with a column for
which the pairing at $v$ is nonzero. Every term with $i<k$
vanishes because $|v_i u|<j$. The last term is nonzero, contrary
to $y\in H$. This proves the claim. Since
$L\cap V_C\subseteq H\cap V_C=K_S$, we obtain
\[
 \begin{split}
   j&\le \dim(V/(L+V_C))=n-m-\dim\pi L,\\
   |w_0v|&\le b(L)+1+j
                \le n-m+1+\wt(K_S).
 \end{split}
\]
Averaging in \eqref{eq:relpair} proves \eqref{eq:relfine}.

Finally start with a singleton $S_0\subset C$ and form
$S_i=C\cap w_i^{-1}S_{i-1}$ by successive extensions. Since $\Delta(S)\le\Delta$, each costs
at most $n-m+s+\Delta+\wt(V_C)$. After at
most $m-1$ steps we have $S_j=C$. The word $ew_j\cdots w_1$
sends $Q$ into $S_0$. This proves \eqref{eq:relreset}.
\end{proof}

\begin{samepage}
\begin{example}\label{ex:exterior}
Let $C=\F_p^3$ and adjoin $h$ states fixed by each coordinate
translation. Let one further letter $e$ fix $C$ pointwise and
send the new states to the origin. Add arbitrary letters making
the automaton synchronizing. If $h>0$, no word in the three
translations alone takes $Q$ into $C$.

Write $m=p^3$. By \eqref{eq:relfine} and
Proposition~\ref{prop:zero}, only the cardinalities divisible by
$p$ incur a term involving $W(G,A)$. Since $W(G,A)\ll p^{7/3}$,
the construction in the proof gives
\[
     \rt(\A)\le 1+(m-1)(h+2+\Delta)
               +\left\lfloor\frac{m-1}{p}\right\rfloor W(G,A)
           \ll mh+m^{13/9}.
\]
Thus $h=O(m^{4/9})$ additional states preserve the exponent $13/9$.
\end{example}
\end{samepage}

\section*{Computational checks}
The supplementary programs use only the Python standard library.
The program \texttt{table.py} computes Table~\ref{tab:example}.
The program \texttt{small.py} checks extension and reset bounds
by breadth-first search on subsets. We varied one additional map,
exhausting all possibilities on $C_2^2$ and in two five-state
examples. In the latter, the distinguished letters fix the fifth
state and act on $C=\Z/4\Z$ by rotations in one example and by
rotations and reflections in the other. A further fixed letter
sends the fifth state to zero and acts on $C$ by $x\mapsto x$
or $x\mapsto x\bmod 2$, respectively.

Using one random stream with seed 1729, we sampled 64 maps for
each of $C_6$, $C_3^2$, $C_6\times C_2$, $S_3$ and $C_8$. Of the $6\,826$ trials, $6\,284$
were synchronizing. For each synchronizing trial we tested every
nonempty proper subset of $C$ in the two five-state examples and
of $Q$ elsewhere, giving $402\,056$ trial--target pairs. The program also
checks the coset constructions of Proposition~\ref{prop:limit}
at seven moduli by exact division by cyclotomic polynomials.
The proofs are independent of these computations.

\section*{Use of artificial intelligence}
OpenAI's ChatGPT and Codex assisted in developing and checking
the mathematical arguments, including the estimates for rational
representations and maximal tori and the projective plane
calculation. They also assisted in locating and comparing references,
writing and running the verification programs, and drafting and
editing the manuscript.

Both authors take full responsibility for the entire manuscript,
including the proofs, computational results and references.

\end{document}